\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=29mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{needspace}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Finite Coordinate Reduction for Approachability Loss in Lean},
pdfauthor={Arthur Freitas Ramos; David Barros Hulak; Ruy J. G. B. de Queiroz},
pdfsubject={An audited finite loss identity with improper tensor comparators},
pdfkeywords={Blackwell approachability, improper phi regret, finite simplex, Lean 4, formal verification}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\DeltaI}{\Delta_I}
\newcommand{\DeltaJ}{\Delta_J}
\newcommand{\X}{\Delta_{I\times J}}
\newcommand{\App}{\operatorname{App}}
\newcommand{\Reg}{\operatorname{Reg}}

\newcommand{\lift}{\operatorname{lift}}
\newcommand{\decl}[1]{{\small\nolinkurl{#1}}}
\newcommand{\source}[2]{\href{https://github.com/Arthur742Ramos/blackwell-approachability-lean/blob/42b9d7c77e77fc158d44cb31ef320798c3c73492/rate-preserving-reduction/#1}{#2}}
\title[Finite coordinate approachability reduction]{A Finite Coordinate Reduction for Approachability Loss in Lean}
\author{Arthur Freitas Ramos}
\author{David Barros Hulak}
\author{Ruy J. G. B. de Queiroz}
\thanks{Author ORCID identifiers: Arthur Freitas Ramos,
\href{https://orcid.org/0009-0003-3568-0325}{0009-0003-3568-0325};
David Barros Hulak,
\href{https://orcid.org/0009-0002-8056-1774}{0009-0002-8056-1774};
Ruy J. G. B. de Queiroz,
\href{https://orcid.org/0000-0003-1482-0977}{0000-0003-1482-0977}.}
\thanks{Copyright 2026 the authors. Licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{Creative Commons Attribution 4.0 International (CC BY 4.0)}.}
\date{October 1, 2026}
\begin{document}
\begin{abstract}
We explain a Lean 4 development of a finite-coordinate loss-preserving
construction motivated by Theorem 4 of Dann, Mansour, Mohri, Schneider,
and Sivan. Nonempty finite constraint and action index sets give a joint
probability simplex with a canonical action marginal. For each mixed
constraint, a linear comparator adds its outer product with that marginal.
The comparator has mass two and leaves the legal action set. A one-step
pairing identity yields exact equality of finite-horizon approachability
and comparator-regret objectives, with explicit anchored lifts and marginal
decoders. The development also proves a row-wise decomposition with at most
one rank-one term per constraint index. We describe the twelve declarations
registered in Palomar and their historical verification provenance.
The scope is deliberately narrow: the constraint simplex parametrizes
coordinate functions, both causal strategy translations observe original
loss histories, and the comparators have no fixed point in the joint simplex.
Thus the checked statements establish finite algebraic loss preservation;
they do not certify the full published reduction, its fixed-point-defined
improper class, reduced-loss-only feedback, or asymptotic rate theory.
No mathematical novelty or formalization priority is claimed.
\end{abstract}
\maketitle
\raggedbottom

\section{Scope and mathematical context}

Blackwell's approachability theory concerns repeated games with vector
payoffs and target sets \cite{Blackwell1956}. A useful finite-coordinate
objective measures the largest accumulated score among a family of
bilinear constraints. The connection with online regret minimization is
classical; Abernethy, Bartlett, and Hazan give algorithmic reductions
between approachability and online linear optimization
\cite{AbernethyBartlettHazan2011}. Dann, Mansour, Mohri, Schneider, and
Sivan investigate preservation of optimal rates and give a tensor-based
construction in Theorem 4 and Appendix G.5 of their COLT 2025 paper
\cite{DannEtAl2025}. The present article studies the finite-coordinate
algebra of that construction.

Our object is the artifact registered as
\href{https://palomar-registry.org/entry?id=PALOMAR-2026-09-20-000001\&version=1}{PALOMAR-2026-09-20-000001, version 1}
\cite{PalomarReduction}. Its source is the nested project
\texttt{rate-preserving-reduction} at commit
\nolinkurl{42b9d7c77e77fc158d44cb31ef320798c3c73492} of
\texttt{Arthur742Ramos/blackwell-approachability-lean}
\cite{ReductionArtifact}. All implementation claims below refer to this
immutable snapshot, rather than to the repository's current default branch.

Three distinctions determine what the result means. First, a simplex of
constraint coefficients can represent the same constraint function more
than once. Its tensor coordinates are not automatically an intrinsic
tensor product of the set of functions. Second, the checked online
strategies on both sides receive the \emph{original} loss vectors; the
development does not convert arbitrary strategies between different
feedback alphabets. Third, the published paper's Section 2.2 defines its
improper class using a fixed point in the action set for every comparator.
The mass-two comparators here have no such fixed point. We use
``improper comparator'' to mean that its image escapes the legal action
set, without asserting membership in that fixed-point-defined class.
These qualifications are part of the mathematical statement, not merely
implementation details.

The formal result is nevertheless a complete exact identity in its stated
model. It works for every finite horizon, every real payoff tensor, and
every original loss sequence. It gives explicit causal translations in
both directions and preserves their objectives on each individual
sequence. No assumption that the instance is approachable is needed for
these identities, and no existence of a low-loss strategy is concluded.

\section{The finite coordinate model}

Let $I$ and $J$ be nonempty finite sets and let $K$ be a finite set, which
may be empty. They index constraint coordinates, actions, and loss
coordinates, respectively. Fix arbitrary real numbers
\[
             a=(a_{ijk})_{i\in I,\,j\in J,\,k\in K}.
\]
For a finite set $E$, write
\[
 \Delta_E=\left\{p\in\R^E:
      p_e\geq0\text{ for all }e,\quad \sum_{e\in E}p_e=1\right\}.
\]
The action space is $\DeltaJ$, and the coefficient space is $\DeltaI$.
An original loss is any $\ell\in\R^K$. There is no simplex constraint on
$\ell$ and no bounded loss set is specified in the checked theorem.
The scores below are bilinear. The published model also permits
bi-affine constraints; an extension by homogenizing affine coordinates
is not part of the checked development.

\subsection{Scores and redundant constraint parameters}

The coordinate constraints and their mixtures are
\begin{align}
 u_i(p,\ell)&=\sum_{j\in J}\sum_{k\in K}a_{ijk}p_j\ell_k,
                  \label{eq:coordinate-score}\\
 u_w(p,\ell)&=\sum_{i\in I}w_i u_i(p,\ell),\qquad w\in\DeltaI.
                  \label{eq:mixed-score}
\end{align}
Consequently $w\mapsto u_w$ parametrizes the convex hull of the coordinate
functions. The map need not be injective: two rows of $a$ may define the
same function, or every row may be zero. We therefore retain $w$ as a
coefficient vector throughout. The source type \decl{Payoff} imposes no
independence or injectivity condition.

This matters when comparing with the published notation $U\otimes P$.
In this article the tensor realization is
\[
 \X=\left\{x\in\R^{I\times J}:
           x_{ij}\geq0,\quad \sum_i\sum_j x_{ij}=1\right\},
\]
the joint simplex of \emph{coefficient and action distributions}. Its
convex-hull characterization concerns those coordinates. No isomorphism
with a tensor product formed from the literal set of constraint functions
is assumed or proved. For example, if all coordinate functions vanish,
the coefficient simplex still has its full coordinate structure even
though the function family is a singleton.

\subsection{Outer products and the canonical marginal}

For real vectors $w$ and $p$, define their outer product by
$(w\otimes p)_{ij}=w_i p_j$. For a table $x$, define the action marginal
\begin{equation}
                      q(x)_j=\sum_{i\in I}x_{ij}.
                      \label{eq:marginal}
\end{equation}
Both maps are elementary coordinate operations. If $w\in\DeltaI$ and
$p\in\DeltaJ$, then $w\otimes p\in\X$. If $x\in\X$, then
$q(x)\in\DeltaJ$, and
\begin{equation}
              q(w\otimes p)=p\qquad(w\in\DeltaI).
              \label{eq:left-inverse}
\end{equation}
Indeed, nonnegativity is preserved by multiplication and finite summation,
and the relevant total masses are
$(\sum_i w_i)(\sum_j p_j)=1$ and $\sum_j\sum_i x_{ij}=1$.
Equation \eqref{eq:left-inverse} follows by factoring $p_j$ out of the sum.
The registered declarations \decl{outer_jointSimplex},
\decl{marginal_simplex}, and \decl{marginal_outer} express these facts.

\begin{proposition}[Two finite tensor decompositions]\label{prop:hull}
The joint simplex is the convex hull of the product distributions
$w\otimes p$ with $w\in\DeltaI$ and $p\in\DeltaJ$.
Every $x\in\X$ also has a decomposition
\begin{equation}
                  x=\sum_{i\in I}r_i(e_i\otimes p^{(i)}),
                  \label{eq:row-decomposition}
\end{equation}
where $r\in\DeltaI$, each $p^{(i)}\in\DeltaJ$, and $e_i$ is the point
mass at $i$. Thus at most $|I|$ nonzero rank-one terms are required.
\end{proposition}

\begin{proof}
The point mass $e_{(i,j)}$ at a pair is $e_i\otimes e_j$.
Every joint distribution has the coordinate decomposition
$x=\sum_{i,j}x_{ij}e_{(i,j)}$. The coefficients are nonnegative and sum to
one. Conversely, any convex combination of these vertices is a
nonnegative table of total mass one; the same is true for convex
combinations of arbitrary product distributions.

For the sharper statement, put $r_i=\sum_j x_{ij}$. When $r_i>0$, set
$p^{(i)}_j=x_{ij}/r_i$. When $r_i=0$, choose any point mass in $\DeltaJ$,
which is possible because $J$ is nonempty. Nonnegative entries imply that
every entry of a zero-mass row is zero. Thus in both cases
$r_i p^{(i)}_j=x_{ij}$, which proves \eqref{eq:row-decomposition}.
Conversely, any table of the displayed form has nonnegative entries and
total mass $\sum_i r_i=1$.
\end{proof}

The formal statements separate the coordinate-vertex characterization,
\decl{jointSimplex_eq_finiteTensorCombination}, from the row-wise
characterization, \decl{jointSimplex_eq_finiteRowRankOneCombination}.
The point-mass product identity is also a selected declaration. The
decoder $q(x)$ does not choose either decomposition. It is defined
directly on the table, so ambiguity among tensor decompositions cannot
affect the decoded action.

\section{Improper comparators and exact loss equality}

\subsection{The reduced loss map}

Use the ordinary finite dot product on tables,
$\langle x,y\rangle=\sum_{i,j}x_{ij}y_{ij}$. Define a linear map
$M:\R^K\to\R^{I\times J}$ by
\begin{equation}
              (M\ell)_{ij}=-\sum_{k\in K}a_{ijk}\ell_k.
              \label{eq:reduced-loss}
\end{equation}
The minus sign is essential. If $B(x,\ell)=\langle x,M\ell\rangle$, then
\begin{equation}
                  B(w\otimes p,\ell)=-u_w(p,\ell).
                  \label{eq:B-score}
\end{equation}
In Lean, \decl{reducedLoss} implements $M\ell$, \decl{flatten} changes
curried table coordinates to coordinates indexed by pairs, and
\decl{pairing} uses Mathlib's \decl{dotProduct}. The definition
\decl{score} is $\langle w\otimes p,-M\ell\rangle$, so its expansion is
exactly \eqref{eq:mixed-score}.

\subsection{The shift and its image}

For $w\in\DeltaI$ define a comparator on the ambient table space by
\begin{equation}
                    \phi_w(x)=x+w\otimes q(x).
                    \label{eq:shift}
\end{equation}
For fixed $w$ this is a linear map. On product distributions it satisfies
$\phi_w(v\otimes p)=(v+w)\otimes p$, since $q(v\otimes p)=p$.
This is the finite-coordinate version of the algebraic comparator in
Appendix G.5 of the cited paper. Its codomain is the ambient real table
space, not the joint simplex.

\begin{proposition}[Mass-two escape]\label{prop:improper}
For every $w\in\DeltaI$ and $x\in\X$, the comparator $\phi_w(x)$ is
nonnegative and has total mass two. In particular $\phi_w(x)\notin\X$,
and $\phi_w$ has no fixed point in $\X$.
\end{proposition}

\begin{proof}
The marginal $q(x)$ is a probability distribution, so $w\otimes q(x)$
has total mass one. Adding it to the mass-one table $x$ gives total mass
two. A fixed point would have to have both mass one and mass two.
\end{proof}

The selected formal improperness theorem checks escape from the action
set; the no-fixed-point conclusion above is an immediate mathematical
consequence, not an additional registered theorem. It also explains why
the construction cannot be identified with the fixed-point-defined
improper class in Section 2.2 of the published paper. This observation
does not by itself imply failure of sublinear loss on a restricted image
loss set $M(L)$; the present theorem proves neither success nor failure of
such a learning guarantee.

\begin{lemma}[One-step identity]\label{lem:one-step}
For any real table $x$, real vector $w$, and loss $\ell\in\R^K$,
\begin{equation}
 \langle x,M\ell\rangle-\langle\phi_w(x),M\ell\rangle
                  =u_w(q(x),\ell).
                  \label{eq:one-step}
\end{equation}
Here $q$ and $u_w$ are understood by their coordinate formulas, without
requiring $x$ or $w$ to be probability distributions.
\end{lemma}

\begin{proof}
Substitute \eqref{eq:shift} and use additivity of the dot product. The
left-hand side becomes
$-\langle w\otimes q(x),M\ell\rangle$, which is the right-hand side by
\eqref{eq:B-score}. No positivity, boundedness, optimization, or limiting
argument is involved.
\end{proof}

\subsection{Finite-horizon objectives}

Let $T\geq0$. For an original trajectory $p=(p_t)_{t<T}$ in $\DeltaJ$
and a loss trajectory $\ell=(\ell_t)_{t<T}$ in $\R^K$, define
\begin{align}
 A_w(p,\ell)&=\sum_{t<T}u_w(p_t,\ell_t),\\
 \App(p,\ell)&=\sup_{w\in\DeltaI} A_w(p,\ell).
                  \label{eq:app-objective}
\end{align}
For a joint trajectory $x=(x_t)_{t<T}$ in $\X$, define
\begin{align}
 R_w(x,\ell)&=\sum_{t<T}
       \bigl(\langle x_t,M\ell_t\rangle
       -\langle\phi_w(x_t),M\ell_t\rangle\bigr),\\
 \Reg(x,\ell)&=\sup_{w\in\DeltaI}R_w(x,\ell).
                  \label{eq:reg-objective}
\end{align}
One fixed comparator parameter $w$ is used across the entire horizon.
These are raw signed objectives. There is no positive-part operation,
normalization by $T$, or claim that they equal a distance to a target set.

\begin{theorem}[Finite trajectory preservation]\label{thm:trajectory}
For every legal joint trajectory and every loss trajectory,
\begin{equation}
                  \Reg(x,\ell)=\App(q(x),\ell),
                  \label{eq:trajectory}
\end{equation}
where $q$ is applied at each round. Fix any anchor $b\in\DeltaI$ and put
$\lift_b(p)=b\otimes p$. Then for every original trajectory,
\begin{equation}
              \Reg(\lift_b(p),\ell)=\App(p,\ell).
              \label{eq:lift-objective}
\end{equation}
\end{theorem}

\begin{proof}
Summing \eqref{eq:one-step} gives
$R_w(x,\ell)=A_w(q(x),\ell)$ for each $w$.
The two sets of objective values indexed by $w$ are therefore identical,
and their suprema are equal. For the anchored direction, use
$q(\lift_b(p_t))=p_t$ at each round.
\end{proof}

The two maps are a section and a retraction:
$q\circ\lift_b=\mathrm{id}$. The composition $\lift_b\circ q$ need not
be the identity on $\X$. Reconstructing correlations in
a joint table is unnecessary because \eqref{eq:one-step} depends only on
its action marginal. ``Tightness'' in the named Lean predicates means
these two exact objective-preserving translations; it does not assert a
bijection of trajectories.

\begin{remark}[Real suprema and signed values]\label{rem:sup}
For a fixed original trajectory, put
$c_i=\sum_{t<T}u_i(p_t,\ell_t)$. Then
$A_w(p,\ell)=\sum_i w_i c_i$. Since $I$ is finite and nonempty, its
supremum is the finite maximum $\max_i c_i$, attained at a point mass.
This proves, in ordinary mathematics, that the real supremum is taken
over a nonempty bounded set. The registered proof of
\decl{regretLoss_eq_approachLoss} does not formalize this maximizer or
boundedness result: it proves equality of ranges and applies equality
congruence to Lean's real \decl{sSup}. These distinct facts should not
be conflated. The maximum can be negative; if $I,J,K$ are singletons,
$a=-1$, $T=1$, and $\ell=1$, both objectives are $-1$. If $T=0$, or
if $K$ is empty, all scores and both objectives are zero.
\end{remark}

\section{Causal translations in a common information model}

A deterministic online strategy with action space $E$ is modeled as a
function $F:(\R^K)^*\to E$ from finite lists of prior original losses.
Given a list $(\ell_0,\ldots,\ell_{T-1})$, its action at round $t$ is
$F(\ell_0,\ldots,\ell_{t-1})$. In particular it cannot see the current
or a future loss through this argument. Dependence on time is possible
through the length of the list.

For an original strategy $F:(\R^K)^*\to\DeltaJ$ and a joint strategy
$G:(\R^K)^*\to\X$, define
\begin{equation}
 \mathcal L_b(F)(h)=b\otimes F(h),\qquad
 \mathcal D(G)(h)=q(G(h)).
 \label{eq:strategy-maps}
\end{equation}
Each translation uses precisely the same input history as the strategy
being translated. The anchor is fixed once, and is retained explicitly in
the theorem's conclusion.

\begin{theorem}[Common-history strategy preservation]\label{thm:strategy}
For every finite original loss list $\ell$,
\begin{align}
 \Reg(\mathcal L_b(F)(\ell),\ell)&=\App(F(\ell),\ell),
                                      \label{eq:forward-online}\\
 \App(\mathcal D(G)(\ell),\ell)&=\Reg(G(\ell),\ell).
                                      \label{eq:backward-online}
\end{align}
The notation $F(\ell)$ or $G(\ell)$ in these equations denotes the
trajectory generated from the successive prefixes of the list.
\end{theorem}

\begin{proof}
The run of $\mathcal L_b(F)$ is the pointwise lift of the run of $F$;
the run of $\mathcal D(G)$ is the pointwise decode of the run of $G$.
Substitute these identities into Theorem \ref{thm:trajectory}.
\end{proof}

This is the content of the registered endpoint
\decl{algorithmicFiniteTensorTightReduction_of_anchor}. Its strategy
type is \decl{List (Dist d)} $\to A$; \decl{Dist d} means $d\to\R$, not a
probability distribution on $d$. The argument is entirely deterministic.
Mixed actions are returned as vectors in a simplex; the development does
not specify a random seed, sampled action, probability law, or expected
regret. The source uses noncomputable sections; its strategy types and
equalities do not certify executable implementations or running-time
bounds.

\subsection{The feedback boundary}

The reduced pairing loss at a round is $M\ell_t$, but the checked
strategy still observes histories of $\ell_t$. Thus the theorem
\emph{does not} state that an arbitrary original strategy can be run
using only the transformed losses $(M\ell_s)_{s<t}$. No injectivity of
$M$, inverse map, measurable selection, or loss-history lifting is
provided. When $M$ discards coordinates, two different original histories
can give the same transformed history, and an arbitrary strategy may
choose different actions on them.

One can, externally, restrict strategies to depend only on $M\ell$,
or supply an information-preserving encoding of losses. Such choices
would require additional definitions and proofs before claiming a
standard reduction between instances with different feedback spaces.
They are not part of the registered artifact. The exact identities here
are instead statements in a shared original-loss information model.

For any chosen set of allowed original loss sequences, the same
pointwise equalities transfer every uniform finite-horizon upper or
lower bound through the two maps. For example, a guarantee
$\App(F(\ell),\ell)\leq r(T)$ on those sequences gives the identical
bound for $\mathcal L_b(F)$, and the converse holds via $\mathcal D$.
This elementary consequence explains the loss-preservation content.
It is not a checked theorem about worst-case suprema over an unbounded
loss alphabet, minimax optimization over strategies, convergence rates,
or the asymptotic rate definition of the published paper.

\section{A concrete two-by-two example}

The registered examples use $I=J=\{0,1\}$ and one loss coordinate,
with $a_{ij}=1$ if $i=j$ and $a_{ij}=-1$ otherwise. Hence
\[
 u_0(p,\ell)=(p_0-p_1)\ell,\qquad
 u_1(p,\ell)=(p_1-p_0)\ell,\qquad
 M\ell=\begin{pmatrix}-\ell&\ell\\\ell&-\ell\end{pmatrix}.
\]
The Lean file \source{RateReductionExamples.lean}{\nolinkurl{RateReductionExamples.lean}}
instantiates both preservation predicates with the uniform anchor and
checks comparator escape. It serves as a validation instance, not a
new learning-theory theorem.

For an explanatory calculation, take
\[
 x=\begin{pmatrix}1/2&0\\0&1/2\end{pmatrix},\quad
 q(x)=(1/2,1/2),\quad w=e_0.
\]
Then
\[
 \phi_{e_0}(x)=\begin{pmatrix}1&1/2\\0&1/2\end{pmatrix}.
\]
The shifted table has total mass two. Its pairing with $M\ell$ is
$-\ell$, just as the pairing of $x$ with $M\ell$ is $-\ell$; their
difference is zero. The original score $u_0(q(x),\ell)$ is also zero.
The uniform anchored lift of $q(x)$ is the all-$1/4$ table, different
from $x$, but it has the same decoded action and the same regret
increment. This illustrates both exactness and the absence of a
two-sided inverse on joint actions. The displayed numerical calculation
is an exposition of the formulas, rather than a claim that these exact
numerals constitute a separate selected Lean declaration.

\section{Proof architecture and the registered statement surface}

The implementation is in
\source{RateReduction.lean}{\nolinkurl{RateReduction.lean}}. The statement
file \source{RateReductionChallenge.lean}{\nolinkurl{RateReductionChallenge.lean}}
imports only Mathlib and restates the finite model in the namespace
\decl{Blackwell.RateReduction.Palomar}. Its twelve intentional proof
holes specify the comparison targets. The corresponding
\source{RateReductionSolution.lean}{\nolinkurl{RateReductionSolution.lean}}
imports the implementation and proves the matching endpoints by
adapters. Definitions on the two surfaces use the same coordinate
formulas. The comparison configuration selects the following declarations;
all names in this list have the preceding namespace prefix.

\begin{enumerate}
\item \decl{marginal_simplex} proves that the decoder preserves legality.
\item \decl{outer_jointSimplex} proves legality of product distributions.
\item \decl{elementaryTensor_eq_outer_pointMass} identifies coordinate
      vertices with products of point masses.
\item \decl{jointSimplex_eq_finiteTensorCombination} checks the coordinate
      convex-hull characterization.
\item \decl{jointSimplex_eq_finiteRowRankOneCombination} checks the
      row-supported rank-one characterization.
\item \decl{marginal_outer} supplies the left-inverse identity.
\item \decl{pairing_shift_sub_pairing_eq_score} is the one-step algebraic
      identity.
\item \decl{regretSum_eq_approachSum} sums it for a fixed mixed constraint.
\item \decl{regretLoss_eq_approachLoss} transports it to the real-supremum
      objectives.
\item \decl{shift_is_improper} checks universal escape from the joint
      simplex, together with nonemptiness witnesses.
\item \decl{finiteTensorTightReduction_of_anchor} packages the two
      finite-trajectory translations for the supplied anchor.
\item \decl{algorithmicFiniteTensorTightReduction_of_anchor} packages
      the two causal common-history strategy translations.
\end{enumerate}

The proof follows the mathematical dependency order rather than invoking
a general approachability theorem. Finite sums establish mass identities;
coordinate point masses give the first hull theorem. For the row theorem,
the private definition \decl{conditionalRow} divides a positive row by
its total mass and uses a chosen point mass for a zero row. A
single-entry-versus-row-sum inequality proves that a nonnegative zero-mass
row vanishes. This is the only choice needed for that decomposition; the
decoder and supplied-anchor lift remain explicit coordinate maps.

The one-step proof uses additivity and negation of the finite dot product,
followed by additive algebra. Finite summation then proves the fixed-$w$
horizon identity. At the optimization layer, equality of the two ranges
is proved using the \emph{same} witness $w$ in each direction, and
\decl{congrArg sSup} gives the objective equality. It does not appeal to
compactness or a selected maximizer. Finally, the run-trajectory
identities for strategy lifting and decoding are definitional equalities.
The algorithmic packaging is therefore a short consequence of the
trajectory equalities.

The central objective, improperness, and reduction signatures require
finite nonempty constraint and action index types. In addition, the
headline reduction predicates and \decl{shiftImproper} include
\decl{Nonempty m} $\land$ \decl{Nonempty n} in their conclusions. This makes the
scope nonvacuous: the proof is not a universal statement over an empty
action simplex or an empty comparator family. The loss-coordinate type
requires finiteness but no nonemptiness assumption.

\section{Verification provenance and reproducibility}

\subsection{The historical mechanical record}

The immutable Palomar record reports mechanical verification on
September 20, 2026, at 01:11:27 UTC, and registration at 01:32:50 UTC
\cite{PalomarReduction}. The official workflow is
\href{https://github.com/PalomarRegistry/PalomarSubmission/actions/runs/35480464336}{Actions run 35480464336},
attempt 1, whose recorded conclusion is success
\cite{OfficialVerification}. The record specifies Lean
\texttt{leanprover/lean4:v4.33.0}, Mathlib revision
\nolinkurl{db584cd6d46c92f209a44c0f1c829460d327499d}, and twelve selected
declarations. The project configuration enables NanoDa and permits
\decl{propext}, \decl{Quot.sound}, and \decl{Classical.choice}.
This allowlist describes the permitted logical dependencies; it is not
a statement that each theorem needs every permitted axiom.

For precise identification, the record pins Comparator at
\nolinkurl{575674928e239f5bc452aab72d1dd7b0f1326494}, Lean4Export at
\nolinkurl{15f6055e299ad5b89345e533cc2192f4cc00f659}, NanoDa at
\nolinkurl{68d5ca9db226849b41a6fff59d796ff19d0a8840}, and Landrun at
\nolinkurl{811cfff51ceaf3d9843708aa6d22e9b84ccac8b4}.
The mechanical report SHA-256 is
\nolinkurl{1d4cb886ff3f33b52e007120e146c2dbe426b047d6da0105f62e64a9841949f2}.
The public JSON record supplies the durable evidence path and preservation
receipt, as well as the source and tool pins.

The statement file is recorded as 328 lines and 14,451 bytes, with
SHA-256
\nolinkurl{913b9db7a1c7963515b60c7aafef700ea5d3d4505d03b2afeef2257077bfbe05}.
The solution file SHA-256 is
\nolinkurl{25e7e13e22f1e323e720e7b432c5090cae4e115dd36b5bd9ddf08e40a706269d}.
The registry's trust field is \texttt{high}; it also records that the
Challenge exceeds the preferred audit surface. Its review outcome is
\texttt{neutral}, with no listed warnings. Neither a successful machine
check nor these labels are a human mathematical referee report, and they
do not settle correspondence with every convention in the source paper.

\subsection{Checks for this exposition}

During manuscript preparation, the pinned source and public record were
inspected and the local statement and solution bytes were checked against
the two recorded SHA-256 hashes. The mathematical exposition was
independently checked against the source definitions and the published
paper, and the manuscript was compiled and visually inspected. These are
manuscript and source-consistency checks. No fresh Lean build, Comparator
replay, or NanoDa replay is claimed here. The proof-checking evidence
described above is historical evidence from the registered snapshot.

A reader wishing to repeat the project gate can obtain the pinned
repository, enter \texttt{rate-preserving-reduction}, and run
\texttt{bash scripts/verify-palomar.sh}. The script includes source-shape
and metadata gates, a Lake build, a renderer audit, the named axiom audit,
and the example check. Its separate Comparator script describes the
pinned external checking tools. Running these commands is a reproducibility
procedure, not an assertion that they were executed for this manuscript.

This nested project is distinct from the earlier irreducibility entry
\href{https://palomar-registry.org/entry?id=PALOMAR-2026-09-10-000003\&version=1}{PALOMAR-2026-09-10-000003, version 1}.
The registry identifies the two projects as independent: this reduction
has its own Challenge, Solution, and configuration and no proof dependency
on that earlier artifact. The present exposition does not import or
re-prove the earlier irreducibility results.

\subsection{Licensing and AI assistance}

The registered Lean repository snapshot is licensed BSD-3-Clause. This
manuscript and its TeX and BibTeX sources are licensed CC BY 4.0; that
manuscript license does not relicense the Lean artifact, its dependencies,
or the cited papers.

GPT-6.1 assisted with drafting, source cross-checking, and typesetting this
manuscript. The pinned artifact's metadata separately reports GPT-5 Codex
assistance for historical proof engineering. Manuscript assistance is not
an attribution of the original Lean proof work to GPT-6.1. AI-assisted
source review is not a claim of independent human refereeing.

\section{Conclusion}

The registered artifact supplies a finite-coordinate joint-simplex model,
a decomposition-independent marginal, a universally escaping linear
comparator, and exact finite loss equalities. Anchored lifting and
marginal decoding extend those equalities to deterministic causal
strategies in the same original-loss information model. Its row-wise
decomposition also makes the coordinate tensor hull explicit with at
most one rank-one term per constraint index.

The scope is an algebraic specialization inspired by the published
tensor construction. It does not identify the coefficient representation
with a possibly redundant function-family tensor product, implement
arbitrary strategies with reduced-loss-only feedback, or establish the
published fixed-point-defined improper class. It also proves no general
bounded-convex theorem, randomized strategy theorem, computational
complexity guarantee, approachability criterion, or asymptotic minimax
rate result. Retaining these boundaries makes the source of the exact
identity and the meaning of the verified statements directly inspectable.

\clearpage
\bibliographystyle{amsplain}
\bibliography{references}
\end{document}